\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={What the inputs reveal about neural prediction},
pdfsubject={A spectral law for the log loss of shallow and residual networks}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}

\newcommand{\FD}{F}
\newcommand{\bbN}{\mathbb N}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Div}{\mathop{\mathrm{KL}}}
\newcommand{\sig}{\sigma}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries What the inputs reveal about neural prediction\par}
\vspace{.45em}
{\large A spectral law for shallow and residual tanh networks\par}
\vspace{.5em}
{\small 1 January 2027}
\par\medskip{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}
\end{center}

\begin{abstract}
For each sequence of points in a fixed-dimensional cube, we characterize the minimax excess log loss against every width of a norm-bounded tanh network. Form one matrix from the inputs alone. The answer at width $w$ is, up to fixed factors, the sum of $\log(1+\lambda)$ over its largest $w$ eigenvalues. The same formula holds for a residual network of fixed state dimension and $w$ steps. No separation, distribution or regularity of the observed points is required. One forecaster attains the upper bounds without knowing the horizon, the eventual design, or the comparator width. For unbounded width there is a direct implementation with polylogarithmic space and update cost. Conversely, on each prescribed design, even random frozen hidden weights typically suffice for the lower bound. The proof converts directional tests of an analytic activation into a determinant by charging each generalized eigenvalue once.
\end{abstract}

\section{A measurement before any labels arrive}
Suppose two binary prediction problems have the same number of observations and the same neural architecture. In the first problem the input is one point repeated many times. In the second the inputs fill out a fine grid. The first task only asks the predictor to compete with a constant probability. How much more can it cost to compete on the second task? What happens for inputs somewhere between these extremes, including rows that almost coincide?

Fix a positive integer $p$ and points $X=(x_1,\ldots,x_n)$ in $[-1,1]^p$. Define
\begin{equation}\label{e:kernel}
 K_a(s,t)=\prod_{j=1}^p(1-e^{-a}x_{sj}x_{tj})^{-1},\qquad
 F_w(a)=\sum_{i=1}^{\min(w,n)}\log(1+\lambda_i(K_a))
\end{equation}
with $\lambda_i$ in decreasing order and $a>0$. All logs are natural. The matrix is positive semidefinite by its monomial expansion. A single scale $a=1$ suffices. All constants below may depend on the dimension and fixed positive parameter bounds. In particular they are not uniform in $p$.

At step $t$ a forecaster observes $x_t$, assigns probabilities to a bit, and learns $y_t$. A logit function $f$ has Bernoulli probabilities with mean $\sig(f(x))=(1+e^{-f(x)})^{-1}$. Write $P_f(y\mid X)$ for the product of these probabilities for a fixed label string. For a class $\mathcal H$ define
\[
 R_X(\mathcal H)=\inf_Q\sup_{y\in\{0,1\}^n}
 \log\frac{\sup_{f\in\mathcal H}P_f(y\mid X)}{Q(y\mid X)}.
\]
For the infimum we allow advance knowledge of $X$. Thus any joint law over the labels can be used by factoring it into successive conditionals. Our upper bounds use only the current and earlier inputs and past labels. We call $X$ the design. The benchmark concerns the cost of competing with a class under arbitrary labels. It does not measure the error on new draws from a data distribution.
\subsection{Three neural classes}
For fixed $A,L>0$ let $\mathcal S_w$ consist of logits
\[
 f(x)=\sum_{j=1}^w a_j\tanh(b_j+v_j^\T x),\qquad
 \sum_j|a_j|\le A,\qquad |b_j|+\nm{v_j}_1\le L.
\]
Let $\mathcal D_w$ use state dimension $p+1$, initial state $(x,0)$, last-coordinate output and $w$ residual steps
\[
 z_{j+1}=z_j+\alpha_j\tanh(B_jz_j+c_j),\qquad
 \alpha_j\ge0,\quad\sum_j \alpha_j\le A .
\]
The maximum over rows of the absolute row sum plus absolute bias is at most $L$. The state resets for each example. Width or depth $\infty$ denotes the union over all finite values. Finally let $\mathcal D_{\rm all}$ allow any finite state dimension at least $p+1$, zero padding and any finite number of such steps, retaining the same budgets.

\begin{theorem}[One design at a time]\label{t:main}
For all $n\ge1$, every design and $1\le w\le\infty$,
\begin{align*}
 R_X(\mathcal S_w)&\asymp_{p,A,L} F_w(1),&
 R_X(\mathcal D_w)&\asymp_{p,A,L} F_w(1),\\
 R_X(\mathcal D_{\rm all})&\asymp_{p,A,L} F_\infty(1).
\end{align*}
One causal forecaster satisfies all the upper comparisons on each realized path without knowing the width, depth, horizon or future inputs. For the $F_\infty$ bound alone, a forecaster uses $O_{p,A,L}(\log^{2p}(2t))$ real registers and arithmetic operations per step, including scalar logistic evaluation.
\end{theorem}

\begin{theorem}[Freezing the hidden layer]\label{t:frozen}
Fix a design independently of the hidden weights. Draw $w<\infty$ hidden rows independently from a common law supported on the admissible row set and dominating a positive multiple of Lebesgue measure on a cube about zero. Let $\mathcal S_w^{\rm fr}$ vary only the readout, subject to the same bound. For constants $c,c',C>0$ also depending on the row law,
\[
 \Prb\{c F_w(1)\le R_X(\mathcal S_w^{\rm fr})\le C F_w(1)\}
 \ge 1-\exp(-c'w).
\]
The learner in the minimax definition may know the entire dictionary.
\end{theorem}

This statement is pointwise in the design. For example, with a single frozen feature an adversary may be able to choose all inputs on its zero set. Then the frozen class gives only the fair coin while $F_1(1)\ge\log(1+n)$. The order comparison does not identify leading constants, training dynamics or benefits under a particular distribution of labels.

\smallhead{Dependence on the fixed budgets.}
The local construction below can use $M=\lceil 5+16Le^{2LA}/\pi\rceil$ intervals on each axis, hence $M^p$ boxes. The comparison back to the original design costs at most $2^p b^p$ per box with $b=\log(8eM^2)$ by the monomial sum. The bounded-logit curvature and parameter covers contribute separate factors. Shallow networks alone need only $4L/M<\pi/4$. In the lower argument the row scale must fit the hidden weight bound, and the continuation step uses an exceptional fraction of order $\rho^{4(p+1)}$ with $\rho$ chosen after the spectral scale. These factors do not give matching uniform rates as $p,A,L$ vary.

\subsection{Comparison and proof outline}
Log-loss minimax theory relates hindsight likelihoods to normalized envelopes and entropy \cite{sht,liu,jia}. Vovk \cite{vovk} treats analytic function classes via metric entropy. See also \cite{raman} for prediction with transductive inputs. The neural approximation and estimation questions in \cite{barron,siegel} involve related dictionaries. Accumulating terms in extra coordinates of a narrow network is an established construction, related to \cite{kidger,peyre}. Log determinants are standard in kernel information gain \cite{vakili} and online regression. We use the projected second-order method of \cite{luo,cal,jez}. Our question asks for matching bounds on \emph{each} observed input sequence, simultaneously across sizes and with fixed weight budgets.

A global parameter net would typically cost $w\log n$. A full analytic kernel bound ignores $w$. Both may be excessive on clustered inputs. We first show that truncating the kernel spectrum to $w$ eigenvalues is stable under a fixed change in analytic scale. For the upper bound we pay for a coarse parameter approximation, then predict its much smaller analytic residual online. For the converse we detect each direction by a tanh feature. The detector can be weak when the direction is nearly invisible at a smaller analytic radius. An ordered choice of directions controls the total log-volume loss despite this nonuniformity. The proof gives the lower bound directly for frozen random features.
\section{The spectral estimates}
For $h\in\bbN_0^p$ write $|h|=\sum h_j$ and let $z_h$ be the column of monomials $x_t^h$. Then $K_a=\sum_h e^{-a|h|}z_hz_h^\T$. For any $s>0$ use $F_w(a;s)$ for \eqref{e:kernel} applied to $s K_a$, with $s=1$ implicit. Define
\[
 D_w(a;s)=\sum_{i\le \min(w,n)}\frac{s\lambda_i(K_a)}{1+s\lambda_i(K_a)}.
\]

\begin{lemma}[Change of scale]\label{l:scale}
For every design, $0<a\le b$ and $s>0$,
\begin{align}
 F_w(b;s)&\le F_w(a;s)\le (b/a)^p F_w(b;s),\label{e:sc}\\
 D_w(a;s)&\le C_{a,p}\big(1+F_w(a;s)^{p/(p+1)}\big).
 \label{e:ed}
\end{align}
\end{lemma}
\begin{proof}
Hold $s$ fixed. Write $K=s K_a$, $m=\min(w,n)$ and let $P$ be an orthogonal projection onto $m$ leading eigenvectors. For $j\le p$, $k\ge1$ put $Q_j=\diag(x_{1j},\ldots,x_{nj})$ and let $T_{jk}$ be the part of the expansion of $K$ with $h_j\ge k$. The shift of the monomial index gives
\[
 -\partial_a K=\sum_{j,k}T_{jk},\qquad
 0\preceq T_{jk}=e^{-ak}Q_j^k K Q_j^k\preceq K .
\]
The last comparison follows from the subseries. Moreover each $Q_j$ is a contraction, so $\lambda_i(T_{jk})\le e^{-ak}\lambda_i(K)$ by the singular value inequality applied to $Q_j^k K^{1/2}$.

With $T=T_{jk}$, the trace $\tr P(I+K)^{-1}T$ is at most the sum of the top $m$ eigenvalues of $(I+K)^{-1/2}T(I+K)^{-1/2}$ since $P$ commutes with $K$. Those eigenvalues equal the corresponding ones of $T^{1/2}(I+K)^{-1}T^{1/2}\preceq T(I+T)^{-1}$. Consequently
\[
 \tr P(I+K)^{-1}T_{jk}\le
 \sum_{i\le m}\frac{e^{-ak}\lambda_i(K)}{1+e^{-ak}\lambda_i(K)} .
\]
For each eigenvalue the sum over $k\ge1$ is bounded by the integral from zero to infinity, namely $\log(1+\lambda_i(K))/a$. Summing over $j$ gives
\begin{equation}\label{e:moment}
 \tr P(I+K)^{-1}(-\partial_a K)\le (p/a)F_w(a;s).
\end{equation}
All series converge locally uniformly in $a>0$ for a fixed design.

The left side is $-\partial_a F_w(a;s)$ at differentiability points. Indeed $F_w$ is locally Lipschitz by the eigenvalue perturbation bound. Freeze a matrix $U$ of top orthonormal columns at the scale considered. Then $\log\det(I+U^\T K U)$ is a smooth lower support by interlacing, with the same derivative whenever $F_w$ is differentiable. Integration gives \eqref{e:sc}, including at eigenvalue crossings.

Finally each leverage $s e^{-a|h|} z_h^\T P(I+K)^{-1}z_h$ belongs to $[0,1]$ by rank-one domination. Their sum is $D_w(a;s)$ and their first moment in $|h|$ is the left side of \eqref{e:moment}. Split at radius $\max(1,F_w(a;s)^{1/(p+1)})$, bounding the inner sum by lattice count and the outer sum by the first moment divided by the radius. This gives \eqref{e:ed}.
\end{proof}

\begin{corollary}\label{c:tail}
For fixed $a$, $F=F_w(a)\ge\log(1+n)$. If $d$ counts all eigenvalues at least one among the first $m$, then
\begin{equation}\label{e:trunc}
 d=O_{a,p}(F^{p/(p+1)}),\qquad
 \sum_{i\le d}\log\lambda_i(K_a)=F-o(F)
\end{equation}
uniformly as $n$ grows. Also, for $s\in(0,1]$ such that $s\lambda_{w+1}(K_a)\le1$, taking a missing eigenvalue to be zero,
\begin{equation}\label{e:rescale}
 F_\infty(a;s)\le C_{a,p}(1+F_w(a)).
\end{equation}
\end{corollary}
\begin{proof}
The constant monomial implies the first bound. Each retained eigenvalue contributes at least $1/2$ to $D_w$. The sum of omitted log terms is at most twice $D_w$, and replacing $\log(1+\lambda)$ by $\log\lambda$ on retained indices costs at most $d\log 2$. For the last statement write $G=F_\infty(a;s)$. All terms beyond $w$ together contribute at most $2D_\infty(a;s)$. Hence $G\le F_w(a)+C(1+G^{p/(p+1)})$ by Lemma~\ref{l:scale}, which proves \eqref{e:rescale}.
\end{proof}
\section{What one hidden row can detect}
For a test vector $y\in\R^n$ let $N_a(y)=(y^\T K_a y)^{1/2}$. Denote a sampled hidden column by $v=(\tanh(b+\theta^\T x_t))_{t=1}^n$. We need a probability of detection uniform even over designs with very small positive eigenvalues.

\begin{lemma}[Directional measurement]\label{l:test}
For a row law as in Theorem~\ref{t:frozen} there are $B>1$, $\beta>0$, $q>0$ and $c>0$ with $\beta B^p\le 1/4$ such that whenever $N_B(y)>0$,
\[
 \Prb\left\{|y^\T v|\ge c N_B(y)
           \left(\frac{N_B(y)}{N_1(y)}\right)^\beta\right\}\ge q .
\]
\end{lemma}

\subsection{Continuation from most of a real cube}
Let $G$ be holomorphic on a neighborhood of the closed complex polydisc of radius 4 in $l$ variables and bounded there by $M$. For sufficiently small $\rho>0$ suppose $|G|\le \tau$ on the real cube $[-1,1]^l$ except for a fraction at most $(\rho^4)^l$ of its volume, where $0<\tau\le M$. We claim
\begin{equation}\label{e:continue}
 \sup_{|z_j|\le\rho}|G(z)|\le \tau^{1-\gamma}M^\gamma,\qquad
 0<\gamma\le C_l\rho .
\end{equation}

In one variable, $H(w)=G((w+w^{-1})/2)$ is bounded by $M$ on $1\le |w|\le2$. The exceptional open arcs $E=\{|H|>\tau\}$ of the unit circle have normalized length $O(\rho^2)$. Indeed the pushforward law of $(w+w^{-1})/2$ there is the arcsine law. The endpoint intervals of length $\rho^4$ have mass $O(\rho^2)$ and the remaining density is $O(\rho^{-2})$.

Let $P_E$ be the exterior-disk Poisson integral of $\ind_E$, obtained by inversion from the disk. A harmonic majorant of $\log|H|$ on the annulus is
\[
 \log \tau+\log(M/\tau)\left(\frac{\log|w|}{\log 2}+P_E(w)\right).
\]
It dominates on the outer circle, has sufficient inner limits on open exceptional arcs, and at all other inner points $|H|\le \tau$ and $P_E\ge0$. The subharmonic maximum principle proves the comparison, also at zeros. On $|w|=e^\rho$ the Poisson kernel is $O(1/\rho)$, so $P_E=O(\rho)$. The image is an ellipse of semiminor axis $\sinh\rho\ge\rho$. The maximum modulus principle inside the ellipse proves \eqref{e:continue} for the whole disk of radius $\rho$.

For $l\ge2$ put $b=\rho^4$. Apart from a fraction at most $b^{l-1}$ of the remaining real coordinates, the first-coordinate fiber has exceptional fraction at most $b$ by Markov's inequality. Bound those good fibers on the first complex disk. For each such complex argument the remaining function satisfies the induction hypothesis with this improved real bound. Composing the powers proves \eqref{e:continue} with exponent at most $C_l\rho$.

\subsection{Testing monomials}
\begin{proof}[Proof of Lemma~\ref{l:test}]
Take $l=p+1$ and fix $\delta>0$ small enough that $[-\delta,\delta]^l$ is in the domination cube, $l\delta<L$ and $4\delta l\sqrt e<1/2$. Form
\[
 G(z)=\sum_{t=1}^n y_t\tanh\left(\delta(z_0+\sum_{j=1}^p z_j x_{tj})\right).
\]
The power series of $\tanh z$ at zero has odd coefficients $(-1)^j c_j$ with $c_0=1$ and $(2j+1)c_j=\sum_{i=0}^{j-1}c_i c_{j-1-i}$ for $j\ge1$, by its differential equation. Induction gives $3^{-j}\le c_j\le1$. Since $|y^\T z_h|\le e^{|h|/2}N_1(y)$ for the sampled monomial $z_h$, the contribution of degree $D$ on the radius-four polydisc is bounded by $(4\delta l\sqrt e)^D N_1(y)$. This gives a holomorphic function bounded by $M=C N_1(y)$ on a neighborhood.

For each multi-index $h$ choose $k=0$ or $1$ so $D=|h|+k$ is odd. The coefficient of $z_0^k\prod_{j=1}^p z_j^{h_j}$ in $G$ has magnitude at least $(\delta/\sqrt3)^D |y^\T z_h|$, since the multinomial coefficient is at least one. If the real-cube condition of \eqref{e:continue} holds, Cauchy's estimate gives
\[
 |y^\T z_h|\le
 \left(\frac{\sqrt3}{\delta\rho}\right)^{|h|+1}
 \tau^{1-\gamma}(C N_1(y))^\gamma.
\]
Take $B=2\log(2\sqrt3/(\delta\rho))$, square and sum with weights $e^{-B|h|}$. The remaining series is geometric. Rearranging gives
\[
 \tau\ge c_\rho N_B(y)\big(N_B(y)/N_1(y)\big)^\beta,\qquad
 \beta=\gamma/(1-\gamma).
\]
Now $\beta B^p\to0$ as $\rho\downarrow0$. Fix $\rho$ satisfying the desired constraint. Taking $\tau$ to be half the displayed lower bound, reducing $c_\rho$ if needed, shows that the exceptional fraction must exceed $(\rho^4)^l$. The domination assumption converts this to a fixed positive probability under the row law.
\end{proof}
\section{From one detected direction to many distinguishable laws}
We prove both lower bounds. Fix a sufficiently large $n$ uniformly over designs. First aim for $m\le n$ directions, and write $F=F_m(B)$. Let the columns of $U$ be the leading $d$ orthonormal eigenvectors of $K_B$, where $d$ counts all eigenvalues at least one among the first $m$. Let $\Lambda$ be their diagonal eigenvalue matrix. Define
\[
 T=\Lambda^{-1/2}U^\T,\qquad G=T K_1 T^\T.
\]
Then $T K_B T^\T=I$ and $G\succeq I$. Write $1\le r_1\le\cdots\le r_d$ for the eigenvalues of $G$ in \emph{increasing} order. By interlacing and Lemma~\ref{l:scale},
\begin{equation}\label{e:charge}
 \sum_{j\le d}\log r_j=\log\det(U^\T K_1U)-\log\det\Lambda
 \le F_m(1)\le B^p F .
\end{equation}

\smallhead{Choosing columns.}
At stage $j$, choose a unit vector $a$ in the span of the first $j$ eigenvectors of $G$, orthogonal to all preceding $T v_i$, $i<j$. This is possible by dimension, with ties settled in a fixed measurable order. Then $y=T^\T a$ has $N_B(y)=1$ and $N_1(y)^2\le r_j$. A column meeting the test of Lemma~\ref{l:test} satisfies $|a^\T T v_j|\ge c r_j^{-\beta/2}$. Thus $T v_j$ is at least that far from the previous span. With $V$ the matrix of accepted columns, multiplying the orthogonal distances yields
\begin{align}
 \log|\det(U^\T V)|&\ge \tfrac12\log\det\Lambda+d\log c
                -\tfrac\beta2\sum_{j\le d}\log r_j\nonumber\\
 &\ge \tfrac38 F-o(F).\label{e:vol}
\end{align}
The second line uses \eqref{e:charge}, \eqref{e:trunc} and $\beta B^p\le1/4$. A single worst-direction estimate would have charged the largest ratio $d$ times. The increasing sequence of available subspaces charges each once.

For deterministic hidden weights take $m=\min(w,n)$ and choose any successful column at each step. This is possible since a permissible row law exists. For frozen random weights take
\[
 m=\min\{n,\max(1,\lfloor q w/2\rfloor)\}.
\]
By decreasing eigenvalue order $F_m(B)\ge(q/4)F_w(B)$. Test successive unused independent columns until the current direction succeeds, then advance. Each trial succeeds with conditional probability at least $q$ until all $d$ directions are covered. If $q w\ge2$ the failure probability is at most $\exp(-qw/8)$ by the binomial lower-tail bound, using common independent uniforms to couple each trial with a Bernoulli of probability $q$. Continue with sure successes after completion. If $qw<2$, only one success is needed and failure has probability at most $(1-q)^w$. On success \eqref{e:vol} holds for a subset of the frozen columns.

\smallhead{Turning volume into prediction cost.}
Use readouts in $[-A/d,A/d]^d$ on the accepted columns and zero elsewhere. Their logits project into the $U$ basis as a parallelepiped of log-volume at least $3F/8-o(F)$, because $d\log(2d)=o(F)$ by \eqref{e:trunc}. A maximal packing at Euclidean distance $F$ covers the parallelepiped by balls of radius $F$ and volume at most $(2F)^d$ each. Since $d\log(2F)=o(F)$, we can retain $M=\lfloor e^{F/4}\rfloor$ alternatives. Their full logits are separated by at least $F$ too.

Each coordinate is bounded by $A$. The logistic derivative has a positive minimum on this interval. The affinity deficit of Bernoulli laws of means $a,b$ is
\[
 1-\sqrt{ab}-\sqrt{(1-a)(1-b)}
 \ge \tfrac18(a-b)^2
\]
by writing the deficit as half the squared distance of square-root probability vectors. The affinity of any two product laws is therefore at most $\exp(-c_A F^2)$. Under any one alternative, the chance another has at least its likelihood is at most the pair affinity by Markov's inequality for the square-root likelihood ratio. The maximum-likelihood decoder has error $o(1)$ under every alternative by a union bound.

Summing the largest likelihood over all label strings gives at least $M(1-o(1))$ by summing over decoding regions. Every forecaster assigns total mass one, so its worst likelihood ratio is at least this sum \cite{sht}. Taking logs and using Lemma~\ref{l:scale} proves the lower bound. A shallow logit is implemented in $\mathcal D_w$ by preserving $x$ and adding one term per step to the last coordinate, with $u_j=|a_j|$ and the sign absorbed by oddness. Thus the lower bound applies to both residual classes.

\smallhead{Small samples.}
For bounded $n$ the upper comparison quantity is uniformly bounded. A hidden unit with a constant positive output gives two distinguishable first-bit laws by flipping the readout. For the frozen case, a small box of rows around a positive bias and sufficiently small slopes gives a uniformly positive output on every input. This box has fixed positive probability. At least one such row is present with probability $1-e^{-\Omega(w)}$. The first-bit likelihood envelope is a lower bound on the full envelope, so adjusting constants proves the lower statements for all $n$.
\section{Equal steps and frozen residual matrices}
The preceding accumulator uses variable step sizes. Equal steps rule out that simulation. We show that the same order survives even if only bias values are fitted.

\begin{theorem}\label{t:fixed}
For each design and finite $w$ there is a choice of the matrices of $\mathcal D_w$ such that with $\alpha_j=A/w$ and only the last-coordinate biases allowed to vary, regret is at least $c F_w(1)$. All the other bias coordinates can be zero. The matrices may depend on $X$ and $w$.
\end{theorem}

\begin{proof}
Use the preceding directional and determinant argument on the derivative columns
\[
 a(\beta,v)_t=\operatorname{sech}^2(\beta+v^\T x_t),\qquad
 |\beta|,|v_j|\le\delta
\]
with $\delta$ a sufficiently small fixed constant as in Lemma~\ref{l:test}. Indeed the series now has coefficients $(-1)^j(2j+1)c_j$ at degree $2j$. The extra linear factor preserves the large-polydisc estimate. Choose the extra bias power $k$ to make $|h|+k$ even instead of odd. The rest of the proof of that lemma is identical with the uniform distribution on this cube.

Take $m=\min(w,n)$, and $U,d,F$ as in the determinant argument with the resulting scale $B$. Choose the $d$ columns maximizing the absolute determinant of
\[
 M=U^\T [a(\beta_1,v_1),\ldots,a(\beta_d,v_d)].
\]
This maximum is attained by compactness. By \eqref{e:vol}, $\log|\det M|\ge3F/8-o(F)$. For sufficiently large $n$ this implies $|\det M|\ge1$ uniformly over designs and widths.

\smallhead{Controlling the neighborhood of the maximizer.}
For every real admissible column, $\nm{M^{-1}U^\T a(\beta,v)}_\infty\le1$ by replacing one column of $M$. For fixed admissible $v$ extend each coordinate in $\beta$ to the ellipse $\beta=\delta(z+z^{-1})/2$, $|z|=2$, and its interior. The imaginary part is at most $3\delta/4$, so the derivative activation has modulus at most two. Cramer's rule and the determinant bound by the product of column lengths give a bound $(2\sqrt n)^d$ there. The Chebyshev coefficients on the real interval are thus bounded at order $k$ by
\[
 2\min\{1,(2\sqrt n)^d\,2^{-k}\}.
\]
Indeed they are Laurent coefficients up to a factor two, integrated on the unit circle or the radius-two circle. The derivative of the $k$th Chebyshev polynomial on $[-1,1]$ is bounded by $k^2$, from its cosine formula. Split the sum at $\lceil d\log_2(2\sqrt n)\rceil$. Each coordinate derivative on $[-\delta,\delta]$ is bounded by
\[
 M_{\rm der}=C\delta^{-1}(1+d\log(2n))^3.
\]
This uses no bound on the condition number of $M$.

\smallhead{Varying only biases.}
Place $\lfloor w/d\rfloor$ copies of each row in the accumulator with its slope fixed. Unused rows have zero argument. Let $\tau=A\lfloor w/d\rfloor/w\ge A/(2d)$. The projected logits as the grouped biases vary are
\[
 g(t)=\tau U^\T\sum_{j=1}^d
  \left(\tanh(\beta_j+t_j+v_j^\T x_i)\right)_{i=1}^n .
\]
Choose a one-sided interval for each $t_j$ of length $r=\min(\delta,1/(4dH))$ starting at zero in a direction keeping the bias in the box. On the product of these intervals the derivative of $\tau^{-1}M^{-1}(g(t)-g(0))$ differs from identity by at most $Hr$ per entry, hence at most $1/4$ in operator norm. Integrating on line segments proves injectivity, and every singular value is at least $3/4$. Change of variables gives image volume at least $|\det M|(3\tau r/4)^d$. Its log differs from the determinant bound by a loss of at most $O(d\log(2d\log(2n)))=o(F)$ by \eqref{e:trunc} and $F\ge\log(1+n)$. The same packing and likelihood proof now applies. For bounded $n$ one may take zero matrices and use constant logits by varying the common bias.
\end{proof}
\section{From continuous networks to online features}
\subsection{Local analyticity at every depth}
Choose an integer $M$ large enough that $\epsilon=1/M$ satisfies $4\epsilon<1$ and $4L\epsilon e^{2LA}<\pi/4$. Partition each axis into $M$ equal intervals with a fixed convention at boundaries. For each box with midpoint $s$ write $x=s+\epsilon u$, so $u\in[-1,1]^p$. The local functions always come from the original parameter sets by this substitution.

On $|u_j|\le4$ the shallow units are holomorphic and bounded by one. Indeed for $|\operatorname{Im} z|\le\pi/4$, $|\tanh z|\le1$ and $|\tanh'(z)|\le2$ by the formulas for the complex hyperbolic functions. At each residual step the imaginary sup norm grows by at most a factor $1+2L\alpha_j$ as long as the preactivations are in the strip. Induction and $\sum \alpha_j\le A$ give precisely this condition at every step. The state sup norm is at most $2+A$. Hence every logit under consideration extends holomorphically to a neighborhood of this polydisc and is uniformly bounded there.

If every scalar parameter of two shallow networks of width $w$ differs by at most $r$, the supremum of their difference on the polydisc is at most $Cwr$. This follows by the row bounds and the derivative estimate along the segment of preactivations. For residual dimension $p+1$ and $w$ steps the state difference $E_j$ in sup norm satisfies
\[
 E_{j+1}\le(1+2L\alpha_j)E_j+C \alpha_j r+r .
\]
This allows the steps themselves to differ by $r$. Iteration gives the same bound $Cwr$. We only need the absolute holomorphic bound for the arbitrary-dimension class.

\subsection{Comparing local and global designs}
In a given box write $K$ for the kernel at scale one on the rescaled inputs, $\widetilde K_b$ for scale $b$ in the same coordinates and $K^{\rm box}_1$ for the original principal submatrix. Since $u^h=\epsilon^{-|h|}(x-s)^h$ has absolute coefficient sum at most $(2/\epsilon)^{|h|}$ as a polynomial in $x$, every vector $y$ on the box obeys
\[
 \left|\sum_{t\ {\rm in\ box}} y_t u_t^h\right|
 \le (2\sqrt e/\epsilon)^{|h|}(y^\T K^{\rm box}_1 y)^{1/2}.
\]
Choose $b>1$ with $e^{-b}(2\sqrt e/\epsilon)^2<1$ and sum the squares with weights $e^{-b|h|}$. Thus $\widetilde K_b\preceq C K^{\rm box}_1$. Lemma~\ref{l:scale}, eigenvalue monotonicity and principal submatrix interlacing imply
\[
 F_w^{\rm local}(1)\le b^p F_w^{\rm local}(b)\le C' F_w(1).
\]
It suffices to run independent forecasters on the fixed number of boxes. The sum of their likelihood comparisons bounds the comparison to any one global function.

\subsection{A computable forecaster for an analytic residual}
Work within one box with local clock $t$. Suppose a known function $g$ is a bounded initial logit and $f-g$ has modulus at most $C\sigma$ on the polydisc, $0<\sigma\le1$. We construct a forecaster whose regret against $f$ on this box is
\begin{equation}\label{e:base}
 O(1+\log\det(I+\sigma^2 K)).
\end{equation}
In particular $g=0,\sigma=1$ covers all sizes. Below, constants are uniform when the analytic and initial logit bounds are fixed.

Write the Taylor coefficients of $f-g$ as $a_h$. Cauchy's estimate gives $|a_h|\le C\sigma 4^{-|h|}$. Use features $\phi_h(u)=\sigma e^{-|h|/2}u^h$ and comparator $\theta_h=\sigma^{-1} e^{|h|/2}a_h$. Their inner product is $f-g$, and $\nm\theta_2$ is bounded. At row $t$ keep just coordinates of degree at most $\lceil 8\log(2t)\rceil$, giving a zero-padded column $v_t$. The norm of the omitted tail is $O_p(t^{-2})$, since the number of degree-$k$ terms is $O_p((1+k)^{p-1})$ and the squared coefficients of the features are bounded by $e^{-k}$. Thus the total logit error is bounded independently of the horizon.

Use the clipped second-order update \cite{luo,cal}. Start $P=I,\xi=0$, adjoining untouched coordinates as needed. At $u=u_t$, $v=v_t$ put
\[
 b=P^{-1}v,\quad h=v^\T b,\quad z=\operatorname{clip}_{[-R,R]}(g(u)+\xi^\T v),
 \qquad \xi'=\xi+(z-g(u)-\xi^\T v)b/h .
\]
Choose $R$ large enough to contain every $g(u)+\theta^\T v$. The constant coordinate ensures $h>0$. Predict $\sig(z)$ and after observing $y$ set
\[
 P^+=P+\gamma vv^\T,\qquad \xi^+=\xi'-(\sig(z)-y)b/(1+\gamma h),
\]
where $\gamma>0$ lower bounds the second derivative of the logistic loss on $[-R,R]$. Let $\ell_y(z)=\log(1+e^z)-yz$ and $\nm u_P^2=u^\T P u$. The projection to $\xi'$ cannot increase distance to $\theta$ in the old metric, since the shortest displacement for a given output shift is along $P^{-1}v$. Curvature and expansion of the new squared distance give
\begin{align*}
 2[\ell_y(z)-\ell_y(g(u)+\theta^\T v)]
 &\le \nm{\xi-\theta}_P^2-\nm{\xi^+-\theta}_{P^+}^2
    +h/(1+\gamma h).
\end{align*}
Here $(P^+)^{-1}v=b/(1+\gamma h)$ and the gradient magnitude is at most one. Sum using $h/(1+\gamma h)\le\gamma^{-1}\log(1+\gamma h)$ and the determinant lemma. The result is bounded by a constant plus a constant times $\log\det(I+\gamma VV^\T)$ where $V$ stacks the truncated rows. The omitted logit error costs $O(1)$ since the loss is Lipschitz.

The truncation moves with time. If $\Phi$ is the full feature matrix and $E=V-\Phi$, then
\[
 VV^\T\preceq 2\sigma^2 K+2EE^\T,\qquad \tr EE^\T=O_p(1).
\]
A positive semidefinite increment to a matrix above identity increases its log determinant by at most the trace of the increment, by integration of the derivative. This proves \eqref{e:base}. The argument avoids assuming a common coordinate projection for all rows. There are $O_p(\log^p(2t))$ active coordinates and an inverse rank-one update costs the square of this number. For $g=0$ this proves the computational assertion of Theorem~\ref{t:main}.

\section{Adapting to size without knowing the design}
Continue to work on a single box. Let $\lambda_i$ be the eigenvalues of its local $K$, and write $F=F_w^{\rm local}(1)$. Give the component $g=0,\sigma=1$ half the prior mass. Split the rest equally between the two parameterizations of finite size, and within each allocate mass proportional to $(1+q)^{-2}(1+k)^{-2}$ to each pair $q,k\ge1$ of integers. For a pair put $\sigma=2^{-k}$. Cover the admissible size-$q$ parameter set by grid cells of coordinate side $\sigma/q$. Fix one admissible representative per nonempty cell. Distribute the pair mass uniformly over their logits $g$, running the rule \eqref{e:base} for each. The log number of representatives is at most $Cq\log(C'q/\sigma)$ because the bounded parameter space has at most $C_p q$ coordinates. 

Average the next-bit probabilities with posterior weights proportional to the prior times each forecaster's past likelihood. Pathwise, the product of mixture probabilities equals the mixture of products. Thus competing with one component costs at most its negative log prior, even for inputs chosen as functions of preceding outcomes.

If $\lambda_{w+1}\le1$ the initial component suffices by \eqref{e:rescale}. Otherwise $w$ is finite and $w\le 2D_w^{\rm local}(1;1)=O_p(1+F^{p/(p+1)})$. Compare retrospectively with $q=w$ and
\[
 k=\left\lceil\tfrac12\log_2\lambda_{w+1}\right\rceil.
\]
The center of the comparator's cell has complex error at most $C\sigma$ by the parameter estimates. Since $\sigma^2\lambda_{w+1}\le1$, \eqref{e:rescale} gives an $O(1+F)$ bound for the component. Its negative log prior is also $O(1+F)$, using
\[
 w\log(2w)=O(1+F),\qquad
 wk=O\big(w+w\log(1+\lambda_{w+1})\big)=O(F).
\]
No such selection occurs during prediction. Summing over occupied boxes proves both upper bounds since $F_w(1)\ge\log(1+n)$ globally. This proves Theorems~\ref{t:main} and~\ref{t:frozen}. The size-adaptive mixture is a mathematical predictor. We do not claim an efficient implementation of its countably many components.
\section{Examples and a finite likelihood calculation}

\smallhead{Repeated observations.}
At one point repeated $n$ times the matrix has one positive eigenvalue between $n$ and $C_p n$. Thus all costs have order $\log(1+n)$ regardless of width. More generally, $r$ distinct observed points give rank at most $r$. This alone does not capture nearly coincident inputs. The contribution of an eigenvalue below one is at most its magnitude.

\smallhead{The largest cost over designs.}
The worst design at given $n,w$ satisfies
\begin{equation}\label{e:worst}
 \sup_X F_w(1)\asymp_p\min\{w,(\log(2n))^p\}\log(2n).
\end{equation}
For the upper bound $K_1$ has trace at most $C_p n$. Cut its monomial expansion at degree $\lceil 4\log(2n)\rceil$. The retained part has rank $O_p(\log^p(2n))$ and the tail has trace $O_p(1)$ by the geometric decay with polynomial multiplicities. Apply the eigenvalue bound for the finite part and the trace bound for an increment. Also each of the first $w$ terms is $O_p(\log(2n))$.

For the reverse bound let $m=\lfloor c_p\log n\rfloor$ for a sufficiently small fixed $c_p>0$ and large $n$. Repeat the tensor grid of $m$ Chebyshev nodes per axis $\lfloor n/m^p\rfloor$ times and add arbitrary rows. In one dimension the nodes are $\cos((j+1/2)\pi/m)$ for $0\le j<m$. The degree $0,\ldots,m-1$ Chebyshev columns on them are orthogonal with squared norms $m$ or $m/2$, by summing cosines of integer multiples of the angles. Taking products gives $m^p$ orthogonal columns of squared norm at least $(m/2)^p$ per grid. Each univariate Chebyshev polynomial of degree $j$ has absolute coefficient sum at most $3^j$ by the two-term recursion. Each product column is therefore a combination of the weighted monomial features $e^{-|h|/2}z_h$ with coefficient norm at most $(3\sqrt e)^{pm}$. Let $Z$ collect the product columns on the repeated grid alone. Then
\[
 ZZ^\T\preceq m^p(3\sqrt e)^{2pm}K_1^{\rm grid}
\]
by Cauchy--Schwarz on the $m^p$ coefficient vectors. The smallest nonzero eigenvalue on the left is at least $c'_p n$. Hence $K_1$ has at least $m^p$ eigenvalues exceeding $n^{1/2}$ for small $c_p$ and large $n$, by principal interlacing. This proves \eqref{e:worst}.

\smallhead{A direct check on ten observations.}
Use the first $w$ of sixteen hidden rows sampled uniformly from $[-1,1]^3$ with NumPy's default generator seeded at 203. Here $p=2$, $L=3$ and $A=4$. Use the same rows on three regular decagons centered at zero with first point on the positive horizontal axis. Radius zero means ten identical rows.

For each of the $2^{10}$ binary strings maximize readout log likelihood on the absolute-sum ball by accelerated projected gradient. The numerical lower bound on the maximum is the largest feasible log likelihood observed. A tangent at any feasible $a$ gives an upper bound by adding $A\nm{\nabla\ell(a)}_\infty-a^\T\nabla\ell(a)$ to that likelihood in log units. Combine these bounds by log-summing the exponentials across strings. The resulting quantity bounds $R_X$ because the normalized best-likelihood envelope attains its log normalizer for a known design \cite{sht}. The largest numerical gap was below $0.000021$ nat, disregarding roundoff. These are floating-point diagnostics, with no interval arithmetic.

\begin{table}[ht]
\centering\small
\caption{Design statistic and computed frozen minimax regret, in nats. Values are for one dictionary.}\label{t:numeric}
\begin{tabular}{@{}r rr rr rr@{}}
\toprule
&\multicolumn{2}{c}{$w=1$}&\multicolumn{2}{c}{$w=4$}&\multicolumn{2}{c}{$w=16$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
Radius & $F_w$ & $R_X$ & $F_w$ & $R_X$ & $F_w$ & $R_X$\\
\midrule
0    & 2.398&1.175&2.398&1.288&2.398&1.356\\
0.01 & 2.398&1.175&2.398&1.300&2.398&1.376\\
1    & 2.463&1.185&4.997&2.252&5.244&3.006\\
\bottomrule
\end{tabular}
\end{table}

As Table~\ref{t:numeric} illustrates, the theorem is an order statement. At the repeated input the statistic is independent of width but the realized range of constant probabilities changes with the sampled rows. At radius one, the cost rises markedly with width. Ten observations cannot test the asymptotic constants or certify a high-probability statement.

An independent implementation of the growing-feature forecaster checked the inverse update against solving the full metric at each step. Over 512 one-dimensional and 35 two-dimensional inputs the largest absolute discrepancy across forecast probabilities and inverse-times-feature coordinates was below $1.1\cdot10^{-15}$. The two-dimensional run already used 630 final coordinates. This checks the update, without claiming an advantage in runtime.

\subsection{Four designs in two dimensions}
Figure~\ref{fig:prices} compares the leading four terms and the full sum. Use the origin repeated, alternating Gaussian clusters centered at $\pm(1/2,1/2)$ with coordinate standard deviation $.05$ clipped to the cube, the curve $(t,t^2)$ at equally spaced $t\in[-1,1]$, and the first $n$ points in row order of a $\lceil\sqrt n\rceil$ square grid. The cluster draws use NumPy seed 1337. We diagonalize the smaller Gram form for all monomials through degree 40. The omitted positive trace is bounded by $n\sum_{j>40}(j+1)e^{-j}<2\cdot10^{-12}$ throughout this range, bounding the truncation error in either sum. The reported values use floating point.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=.047cm,font=\footnotesize]
\begin{scope}[xshift=0.0cm]
\node at (1.5,65) {$F_4(1)$};
\draw[gray!20] (0,0)--(3,0);\node[left] at (0,0){0};
\draw[gray!20] (0,20)--(3,20);\node[left] at (0,20){20};
\draw[gray!20] (0,40)--(3,40);\node[left] at (0,40){40};
\draw[gray!20] (0,60)--(3,60);\node[left] at (0,60){60};
\node[below] at (0,0) {$10^1$};
\node[below] at (1,0) {$10^2$};
\node[below] at (2,0) {$10^3$};
\node[below] at (3,0) {$10^4$};
\draw (0,60)--(0,0)--(3,0);
\draw[thick,graytext] (0.00000,2.3979)--(0.30103,3.0445)--(0.69897,3.9318)--(1.00000,4.6151)--(1.30103,5.3033)--(1.69897,6.2166)--(2.00000,6.9088)--(2.30103,7.6014)--(2.69897,8.5174)--(3.00000,9.2104);
\draw[thick,clay] (0.00000,3.4939)--(0.30103,4.6826)--(0.69897,6.3509)--(1.00000,7.7378)--(1.30103,9.2811)--(1.69897,11.4565)--(2.00000,13.2807)--(2.30103,15.3914)--(2.69897,18.4812)--(3.00000,21.0689);
\draw[thick,pine] (0.00000,4.4182)--(0.30103,5.7401)--(0.69897,7.9799)--(1.00000,9.9958)--(1.30103,12.2426)--(1.69897,15.4913)--(2.00000,18.0959)--(2.30103,20.7768)--(2.69897,24.3840)--(3.00000,27.1367);
\draw[thick,navy] (0.00000,4.9359)--(0.30103,6.5749)--(0.69897,9.0042)--(1.00000,11.6835)--(1.30103,13.6083)--(1.69897,17.0091)--(2.00000,19.7915)--(2.30103,22.4738)--(2.69897,26.0582)--(3.00000,28.8158);
\end{scope}
\begin{scope}[xshift=6.6cm]
\node at (1.5,65) {$F_\infty(1)$};
\draw[gray!20] (0,0)--(3,0);\node[left] at (0,0){0};
\draw[gray!20] (0,20)--(3,20);\node[left] at (0,20){20};
\draw[gray!20] (0,40)--(3,40);\node[left] at (0,40){40};
\draw[gray!20] (0,60)--(3,60);\node[left] at (0,60){60};
\node[below] at (0,0) {$10^1$};
\node[below] at (1,0) {$10^2$};
\node[below] at (2,0) {$10^3$};
\node[below] at (3,0) {$10^4$};
\draw (0,60)--(0,0)--(3,0);
\draw[thick,graytext] (0.00000,2.3979)--(0.30103,3.0445)--(0.69897,3.9318)--(1.00000,4.6151)--(1.30103,5.3033)--(1.69897,6.2166)--(2.00000,6.9088)--(2.30103,7.6014)--(2.69897,8.5174)--(3.00000,9.2104);
\draw[thick,clay] (0.00000,3.4978)--(0.30103,4.6882)--(0.69897,6.3644)--(1.00000,7.7666)--(1.30103,9.3651)--(1.69897,11.6531)--(2.00000,13.6397)--(2.30103,16.0645)--(2.69897,19.8079)--(3.00000,23.1817);
\draw[thick,pine] (0.00000,4.4544)--(0.30103,5.8044)--(0.69897,8.1066)--(1.00000,10.2182)--(1.30103,12.6378)--(1.69897,16.3053)--(2.00000,19.4231)--(2.30103,22.8202)--(2.69897,27.7303)--(3.00000,31.7700);
\draw[thick,navy] (0.00000,5.2421)--(0.30103,7.3867)--(0.69897,10.4479)--(1.00000,15.0254)--(1.30103,17.6068)--(1.69897,24.0558)--(2.00000,30.2311)--(2.30103,36.8398)--(2.69897,46.9212)--(3.00000,55.9556);
\end{scope}
\node[graytext] at (0.65,-15) {Point};
\node[clay] at (2.55,-15) {Clusters};
\node[pine] at (4.45,-15) {Curve};
\node[navy] at (6.35,-15) {Grid};
\end{tikzpicture}
\caption{Spectral prices in nats. The horizontal axis is logarithmic. The repeated point gives $\log(1+n)$ in both panels. At $n=10^4$ the grid gives $28.82$ for four terms and $55.96$ for the full sum. The plots illustrate finite designs.}
\label{fig:prices}
\end{figure}

\section{Limits}
The design law concerns log loss on bounded logits with fixed positive budgets, including available bias coordinates. The dimension enters the constants and the exponent in the register bound. A sign decision, different loss, free weight scaling, or increasing input dimension can change the question substantially. The deep model processes each row separately. Nothing here identifies the cost of a general recurrent state passed between rows. A computationally efficient pathwise forecaster at the \emph{truncated} spectral cost, with controlled finite precision, remains an open problem.

\end{document}